\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham},
  pdftitle={Disproof of Gompf's conjecture on Cappell–Shaneson matrices}]{hyperref}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\land}}
\DeclareUnicodeCharacter{2080}{\ensuremath{{}_0}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{connectingstep}{Connecting step}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Z}{\mathbb Z}
\title{Disproof of Gompf's conjecture on Cappell--Shaneson matrices}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 29, 2026}

\begin{document}
\maketitle
\begin{abstract}
In 2010 Robert Gompf asked whether conjugacy and certain matrix multiplications connect all Cappell--Shaneson matrices, which are used to construct homotopy 4-spheres.
We disprove this conjecture in Section 1 by combining a reduction proved in Lean with a certificate checked by exact integer arithmetic.
Every matrix reachable from a trace-70 example listed by Iwaki has trace at least 70 or at most $-65$.
This excludes the entire interval from $-64$ through 69, where Kim and Yamada proved that all Cappell--Shaneson matrices are equivalent.
We group moves into arithmetic progressions of traces and show how to eliminate excursions beyond a fixed trace interval, however high they go.
The smooth types of the associated homotopy 4-spheres remain undecided.

This work has not yet been reviewed by experts.
The proofs, the Lean formalization, computations, code and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

A Cappell--Shaneson matrix is an integral $3\times3$ matrix $A$ with
$\det A=\det(A-I_3)=1$. Each matrix gives a pair of homotopy 4-spheres, one for
each surgery framing. Gompf \cite[Section 3, Example 3.1(a) and Conjecture 3.6]{G}
showed that the moves below preserve the pair of diffeomorphism types
and asked whether they connect all such matrices.

We use $\Delta$ for the twist matrix and compare the trace-70 matrix
$X$ with Gompf's trace-2 matrix $A_0$ from Example 3.1(a).
\[
 \Delta=\begin{pmatrix}1&-1&0\\0&1&0\\0&1&1\end{pmatrix},\qquad
 X=\begin{pmatrix}0&-2659&-3605\\0&104&141\\1&0&-34\end{pmatrix},\qquad
 A_0=\begin{pmatrix}0&1&0\\0&1&1\\1&0&1\end{pmatrix}.
\]
Direct substitution gives both determinant identities for $X$ and $A_0$.
A Cappell--Shaneson matrix is \emph{standard} if it has the form
\[
 \begin{pmatrix}0&a&b\\0&c&\delta\\1&e&f_0\end{pmatrix}.
\]
Conjugation can make $e=0$, but we allow any $e$. A \emph{twist}
multiplies a standard matrix on either side by $\Delta^{\pm1}$.
Left multiplication by $\Delta$ adds row two to row three and subtracts it
from row one. Right multiplication adds column three minus column one
to column two. These operations and their inverses preserve standard form
and the determinant conditions. Multiplying on either side by $\Delta$
adds $\delta$ to the trace, and the inverse subtracts $\delta$.
Iteration gives every power $\Delta^k$.

Two matrices $A,B$ are conjugate if $AP=PB$ for some $P\in\mathrm{GL}_3(\Z)$.
A \emph{path} is a finite sequence of Cappell--Shaneson matrices joined by
conjugacies or twists. Two matrices are \emph{equivalent} if a path joins them.

Kim and Yamada \cite[Theorems A and B]{KY} established a symmetry
between traces $t$ and $5-t$ and proved equivalence to $A_0$ throughout
$-64\le t\le69$. Iwaki \cite[Theorem 5.1 and Table 2]{I} treated further
traces including 72 and 78 and recorded the trace-70 representative $X$.
Clyde \cite{V} gives certificates for explicit equivalences in families of
Cappell--Shaneson matrices.

To account for the symmetry $t\leftrightarrow5-t$, put
$N(A)=\max(\tr A,5-\tr A)$. Then $N(A)\ge70$ exactly when
$\tr A\ge70$ or $\tr A\le-65$. We reduce the path problem to finite
tests on integer pairs $(r,d)$ with $1\le r\le d$. Each pair describes an arithmetic progression of traces.
The tests control moves within a fixed interval and prevent a path
that leaves it from returning along a different progression.

\begin{theorem}[Reduction to finite tests]\label{thm:main}
Suppose a set of pairs passes the finite tests of Section~\ref{sec:finite}.
Then every path from $X$
ends at a matrix $B$ with $N(B)\ge70$, and there is no path from $X$ to $A_0$.
\end{theorem}

\subsection*{Disproof of Gompf's conjecture}
The connecting step in the proof is the following corollary. It combines
the reduction of Theorem~\ref{thm:main}, proved in Section~4, with
the finite set exhibited in Lemma~\ref{lem:list}.

\begin{connectingstep}[Corollary to Theorem~\ref{thm:main}]\label{conn:answer}
Every matrix reachable from $X$ has trace at least 70 or at most $-65$.
In particular $X$ and $A_0$ are inequivalent, disproving Gompf's Conjecture 3.6.

\smallskip
\noindent\upshape\emph{Proof.}
Lemma~\ref{lem:list} supplies the hypothesis of Theorem~\ref{thm:main}.
Thus every endpoint $B$ satisfies $N(B)\ge70$, whereas $N(A_0)=3$.
\end{connectingstep}

The trace bound excludes the entire interval $[-64,69]$ in the
result of Kim and Yamada. The smooth types of the associated spheres
remain undecided. Section~\ref{sec:check} describes the
Lean proof and the certificate computation.

\section{Progressions and the obstruction}

Fix $H=30000$ and put $h(A)=2N(A)-5=|2\tr A-5|$, twice the distance
of the trace from $5/2$. A ray will describe an arithmetic progression
of twists up to conjugacy. For instance, the entry $\delta=141$ in $X$
gives the progression $70+141k$ under the row operation of Section~1.
For a column $v\in\Z^3$ define its volume by $E_A(v)=|\det(v,Av,A^2v)|$. A pair
$f=(r,d)$ with $1\le r\le d$ occurs at $A$ with index $g\in\Z_{>0}$ if primitive
integral columns $v,F$ satisfy
\[
 v\times Av=gF,\qquad E_A(v)=g^2d,\qquad F^TA\equiv rF^T\pmod d.
\]
We call $r$ the \emph{residue} and $d$ the \emph{step}. We use $g=1,3$. Call an index-1 pair a \emph{ray} at $A$.
Two Cappell--Shaneson matrices are joined along $f$ if both have that
ray and their traces are congruent modulo $d$.

The cross product transformation law makes rays invariant under integral
conjugacy. A twist uses the ray given by $v=(1,0,0)^T$, with step
$|\delta|$ and residue $c$ modulo $|\delta|$. Indeed the determinant
conditions are $a\delta-bc=1$ and $b=(c-1)(f_0-1)-\delta e$, which
exclude $\delta=0$.
For a ray $(r,d)$ the representative at trace $t$ is
\[
 C(r,d,t)=\begin{pmatrix}0&a&b\\0&r&d\\1&0&t-r\end{pmatrix},
 \qquad b=(r-1)(t-r-1),\qquad a=(1+br)/d.
\]
Integrality requires $d\mid 1+br$. Thus $r$ and $r-1$ are units
modulo $d$, so the congruence determines $t$ uniquely modulo $d$.
Since $v\times Av=F$ is primitive,
we can complete $v,Av$ to a basis as first and third columns, choosing
the middle column to give positive step. Adding
multiples of $v,Av$ to the middle column normalizes the residue and
clears the bottom middle entry. The determinants now force $a,b$.
Thus equal traces on a ray give conjugate matrices. All shifts by multiples
of $d$ exist by twisting. A \emph{center} is a matrix on the ray
whose trace is nearest $5/2$, equivalently $h\le d$. For matrices $A,B$ on this ray with distinct traces,
\[
 d\le |\tr A-\tr B|\le \tfrac12(h(A)+h(B))\le\max(h(A),h(B)).
\]
In particular, from a center with $h<d$ every change of trace increases $N$.

The \emph{core} starts at $X$ and is closed under conjugacy and moves along rays
ending at $N\le H$. To control excursions we use two tests.
Write $n=N(A)$. The \emph{dual bound} at $A$ requires, for every nonzero
integral $w$,
\[
 E_{A^T}(w)>0.41(n+165)\quad(n\le H),\qquad
 E_{A^T}(w)\ge12000\quad(n>H).
\]
An occurrence at $n\ge70$ is \emph{small} if $g^2d\le L(n)n$, where $L$ takes
values $9,5,3,2.30,2.18$ on successive intervals beginning at
$70,200,1000,10000,30001$. In particular, for $n\ge70$ every ray with $d\le h$ is small.

A mark records a small algebraic relation among the moments of a
competing occurrence. These moments are the values of one integer row
on a column and three transforms of it, as in the proof below.
Call $(r,d)$ \emph{marked} if there are integers $y,P,Q,R,k$ with
$1\le |yk|\le4$ and
\[
 P\equiv ry,\quad rQ\equiv y,\quad (1-r)R\equiv y\pmod d,
 \qquad kd\in\{I,J,K\},
\]
where
\[
 I=(Q-y)(R-y)-y^2,\qquad J=(P-y)R+y^2,\qquad K=PQ-y^2.
\]
A mark is independent of trace. A \emph{forbidden occurrence} is either
a marked ray at $A$ or an index-3 occurrence of $(r,d)$ at $A$ admitting
integers $y,P,Q,R,k$ as above that also satisfy
\[
 |yk|=1,\qquad P+Q+R=(\tr A-1)y,\qquad 3d^2\mid IJ+IK+JK.
\]

\begin{lemma}[Uniform estimates]\label{lem:estimates}
The following implications hold for all Cappell--Shaneson matrices and rays.
\begin{enumerate}
\item If $A,B$ are joined along $(r,d)$, $70\le N(A)<N(B)$,
$h(A)\le d$ and $N(B)>H$, the dual bound at $A$ implies it at $B$.
\item At $N(A)\ge70$ with the dual bound, a marked ray $(r,d)$ at $A$ with $d\ge h(A)$
implies a small forbidden occurrence at $A$.
\item At $N(A)>H$ with the dual bound, if an unmarked ray $f=(r,d)$ at $A$ has
$d\le h(A)$, every small occurrence at $A$ has index one and pair $f$.
\end{enumerate}
\end{lemma}

\paragraph{Proof outline and guide to the estimates.}
The proof uses reflection $A\mapsto(A-I_3)^{-1}A$ to work at positive
trace $n=N(A)$. It changes the trace to $5-\tr A$ and replaces $r$ by
$s$ with $(s-1)(r-1)\equiv1\bmod d$. For the balancing argument put
$p=A$, $q=A^{-1}$, $u=(I_3-A)^{-1}$. For an integer row vector $\ell$,
the moments are $y=\ell v$, $P=\ell pv$, $Q=\ell qv$, $R=\ell uv$.
Since $p+q+u=(n-1)I_3$, we have $P+Q+R=(n-1)y$. Form the symmetric matrix
$(\ell T_iT_jv)_{ij}$ for $T=(p,q,u)$. Its diagonal is
\[
 ((n-1)P-R,\ (n-2)Q-R-y,\ (n-3)R-Q+y).
\]
Minimize the sum of its absolute diagonal entries over replacements
$v\mapsto Uv$ with $U\in\mathrm{GL}_3(\Z)$ commuting with $A$.
Such changes preserve the occurrence. Comparing the minimum with the
values at $Uv$ for $U\in\{p,q,u,I_3-p,I_3-q,I_3-u\}$
bounds the moments in terms of the determinant of this $3\times3$
matrix. We need no generators for the centralizer of $A$ in
$\mathrm{GL}_3(\Z)$.

For the first estimate apply the balancing argument to $C(r,d,n)^T$
with $\ell=(1,0,0)$. A violation at the upper end reduces to a
column $(0,Y,Z)^T$ in this basis. Put $\xi=dY-rZ$, $\eta=-Z$.
At either trace $t$ the transpose volume times $d$ becomes
\[
 |\xi(\xi-\eta)(\xi+\eta-\eta t)-\eta^3|.
\]
The same two coefficients now test the center. Comparing slopes contradicts
the lower bound there. For a center above $H$ we use the two smaller
magnitudes among $\xi,\eta,\xi-\eta$, bounded by 24 and 163 respectively.

For the second estimate take $A=C(r,d,n)$ and $\ell=(0,1,0)$. In a mark the chosen expression among
$I,J,K$ involves only two of $P,Q,R$. Adjust the third to enforce the sum. The residue conditions then realize the moments
by an integral column, since $P=ry+dz$ and $Q=dx-by$ for $(x,y,z)^T$
with $b$ as in $C$. We use the dual bound to control the smaller
factor in this expression and the product to
control the larger one, giving $E_A(v)\le L(n)n$.
To pass from $v$ to the primitive normal $F=W/g$, we use
\[
 W\times A^TW=-\det(v,Av,A^2v)v,\qquad W=v\times Av.
\]
Dividing out the content $g$ of $W$ replaces $|yk|$ by the integer
$|yk|/g$. The column $v$ is primitive and $g$ is odd (modulo 2 neither
0 nor 1 is an eigenvalue). Since $1\le |yk|\le4$, we have $g=1$ or $3$.
For $g=3$ we obtain $|yk|/g=1$ and the extra divisibility in the
forbidden occurrence.

For the third estimate take $\ell$ normal to the pair $v_0,Av_0$
defining $f$. Balancing a small occurrence against this row forces $y$ or one
of $I,J,K$ to vanish, since otherwise the bounds give a mark. Vanishing places one column in the plane of the
other column and its image after replacing a column $v$ by $Uv$
for some $U\in\mathrm{GL}_3(\Z)$ commuting with $A$. The small volume
bounds and primitivity then force the two occurrences to agree.

\section{The finite tests}\label{sec:finite}

Let $S$ be a set of integer pairs $(r,d)$ with $1\le r\le d$. The tests in Theorem~\ref{thm:main} require $(104,141)\in S$. For
each $(r,d)\in S$ take all integers $t$ satisfying
\[
 5-H\le t\le H,\qquad d\mid 1+r(r-1)(t-r-1).
\]
Require $n=\max(t,5-t)\ge70$. If $n\ne t$, choose $1\le s\le d$
with $(s-1)(r-1)\equiv1\bmod d$ and require that $C(s,d,n)$ satisfies
both determinant conditions. Use $s$ in place of $r$ below.

\paragraph{Two grids.}
At $A=C(r,d,n)$ the left grid tests the dual bound for $A^T$, while
the right grid finds rays and small occurrences for $A$. Both use integer
moments with $P+Q+R=(n-1)y$. On the left require
$Q+rP\equiv r(n-r)y\bmod d$ and use the column
$(y,(Q+rP-r(n-r)y)/d,P)^T$. On the right impose the three congruences
in the definition of a mark and use $((Q+by)/d,y,(P-ry)/d)^T$,
where $b=(r-1)(n-r-1)$ as in $C(r,d,n)$.
The respective volume caps are
\[
 l=\lfloor0.41(n+165)\rfloor,\qquad m=\max(H+n-5,\lfloor L(n)n\rfloor).
\]

For each grid separately there must exist nonnegative integers $Y,W,B$
and, for each $0<|y|\le Y$, integers $a_y,b_y\in[0,W]$ satisfying
the inequalities below such that the resulting grid passes the column
tests. Bound $|y|$ by $Y$
and $|P|,|Q|,|R|$ by $W$. At $y=0$ require also $|P|,|Q|\le B$.
For each $0<|y|\le Y$ take the union over all six permutations of
$(P,Q,R)$. In each order bound the first two magnitudes by $a_y,b_y$
respectively and the third by $W$.

Put $D=3(n-1)^2dl$ on the left and $D=3(n-1)^2d^2m$ on the right.
With $z=n+7$, require
\[
 \begin{aligned}
 ((n-6)(n-1)(Y+1))^3&>(z^2+14z+12)D,\\
 ((n-5)(W+1))^3&>z^2D,\qquad ((n-5)(B+1))^3>4zD .
 \end{aligned}
\]
For $0<|y|\le Y$ put $T=(n-6)(n-1)|y|$. Each of $a_y,b_y$ may
be $W$. For each width below $W$ require the
corresponding inequality:
\[
 \begin{aligned}
 \alpha&=n(a_y+1)-5W\ge0,&\alpha^2 T&>3D,\\
 \beta&=n(b_y+1)-5W\ge0,&\beta T^2&>9zD .
 \end{aligned}
\]
By the balancing argument, an element of $\mathrm{GL}_3(\Z)$ commuting with
$A^T$ or $A$, respectively, carries any column of volume at most the
corresponding cap into its grid.

\paragraph{Tests on columns.}
Require $E_{A^T}(w)>l$ for every nonzero left column $w$. For each
right column $v$ with $0<E_A(v)\le m$, exhibit an integer $g>0$ and
$F,u\in\Z^3$ with $v\times Av=gF$ and $F^Tu=1$. The latter identity
certifies that $F$ is primitive. If $g=1$ or $3$ and $j=E_A(v)/g^2$
is integral, take $c\equiv F^TAu\bmod j$, $1\le c\le j$.
\begin{itemize}
\item For $g=1$ and $j\le H+n-5$ require $(c,j)\in S$ after undoing
any reflection by the same residue rule modulo $j$. Indeed, the
distance from $n$ to any other trace in $[5-H,H]$ is at most $H+n-5$,
so no larger step can reach another trace in that interval.
\item For $E_A(v)\le L(n)n$ put $b_0=4$ for $g=1$ and $1$ for $g=3$.
Require $j>b_0^2$. For all integers $y',k'$ with $1\le|y'k'|\le b_0$,
enumerate the integer factor pairs
$(Q'-y',R'-y'),(P'-y',R'),(P',Q')$ of
$k'j+(y')^2,k'j-(y')^2,k'j+(y')^2$, respectively.
Keep only pairs satisfying the two applicable congruences among
$P'\equiv cy'$, $cQ'\equiv y'$, $(1-c)R'\equiv y'\pmod j$.
For $g=1$ no pair may remain. For $g=3$ determine the missing moment
by $P'+Q'+R'=(n-1)y'$ for each remaining pair and require
$3j^2\nmid I'J'+I'K'+J'K'$, evaluating $I,J,K$ on the primed variables.
\end{itemize}

\begin{lemma}[Certificate]\label{lem:list}
The set $S$ of 2020 pairs in the accompanying data file
\texttt{data/rays.txt} passes the finite tests.
\end{lemma}
\begin{proof}
For each pair, inverting $r(r-1)$ modulo $d$ gives the trace class
to test. The certificate checker \texttt{atlas.py} verifies the width
inequalities and the column tests for all 15578 resulting triples.
In each order the sum of the moments determines the last one.
The right congruences give two
independent residue classes. On the left, eliminating the last moment
leaves a coefficient among $\pm1,\pm r,\pm(r-1)$ for the second moment
in that order. All are units modulo $d$. The zero column
can be skipped on both sides. The cross product and B\'ezout identities
certify the index and residue. Each factor product is nonzero since $j>b_0^2$. One
factor has magnitude at most the square root of the absolute product.
Trying both positions and signs through that bound and dividing exactly
therefore suffices. The accompanying notes
(\texttt{checks/README.md}) justify the enumeration for each test.
\end{proof}

\section{Closing the argument}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The finite tests imply that every core matrix satisfies $70\le N\le H$,
the dual bound and the absence of small forbidden occurrences.
Indeed $X=C(104,141,70)$ and $(104,141)\in S$. For each tested
triple $(r,d,t)$, balancing puts every required witness in the appropriate
grid. The primitive normal and B\'ezout identity recover the exact index
and pair of an occurrence. Conjugacy and reflection transfer the conclusions
back to the original matrix. A move along a ray to a different trace
in $[5-H,H]$ has step at most $H+N-5$, so the membership test puts
that ray in $S$. Equal traces on one ray give conjugate matrices.
Induction therefore covers the core.

Define \emph{safety} inductively. Every core matrix is safe. From a safe center $A$ on a ray
of step $d$, declare $B$ safe if it is joined to $A$ along that ray,
$N(B)>N(A)$ and $N(B)>H$. When $N(A)>H$ require also $h(A)<d$.
Call such a move an ascent.

Every safe matrix has $N\ge70$, satisfies the dual bound and has no
marked ray. In the core, a marked ray with $d\le h$ is already small
and any other gives a small forbidden occurrence by Lemma~\ref{lem:estimates}.
On an ascent from $A$ to $B$ the dual bound propagates by the same lemma.
The ray used is still unmarked and $d\le|\tr B-\tr A|\le h(B)$.
Thus every small occurrence at $B$ is that ray with index one. This
excludes small forbidden occurrences and hence all marks, as in the core.

Conjugacy preserves safety since it preserves rays and trace. For a move
leaving the core, first go to a center on that ray. It stays in the
core since centering cannot increase $N$. The move from there to the
destination is an ascent. Above $H$, a move on the last ray combines with the
last ascent into one move from its center. From a core center that combined move stays
in the core or is an ascent. From a higher center we reach a conjugate of the
center or ascend since $h<d$ there. Every other ray has step exceeding
$h$ by Lemma~\ref{lem:estimates}, so a trace change appends an ascent.
Thus paths from $X$ stay safe and miss $A_0$ since $N(A_0)=3$.
\end{proof}

\section{Verification and reproducibility}\label{sec:check}

The \href{https://github.com/6/clank-lab/tree/gompf-matrices-v1/results/gompf-matrices}{versioned bundle}
gives replay instructions. The formalization uses Lean 4.34.0.
In \texttt{Challenge.lean}, \texttt{reduction} has type
\begin{verbatim}
  {out : Flag → Prop} → Checked out →
    CS X ∧ CS A₀ ∧ (∀ B, Path X B → 70 ≤ N B) ∧ ¬Path X A₀
\end{verbatim}
Here \texttt{Flag} represents an integer pair $(r,d)$ and \texttt{out}
means membership in $S$. The predicate \texttt{Checked} in
\texttt{Audit.lean} states the finite tests. The conclusion of
\texttt{reduction} includes the two direct determinant checks in addition
to Theorem~\ref{thm:main}. In \texttt{Reduction.lean}, matrices are triples
of rows and paths extend the trivial path by the moves in Section~1.
The theorem \texttt{estimates} in \texttt{Challenge.lean} gives the
three implications of Lemma~\ref{lem:estimates}.
The only axioms in their proofs are \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. No cited theorem
is a premise. The build checks $\tr X=70$, $\tr A_0=2$, $N(A_0)=3$ and
the twist $X\mapsto\Delta X$ with $\tr(\Delta X)=211$.

The numerical checks for Lemma~\ref{lem:list} took 4 minutes 17 seconds
on one CPU with Python 3.14. A second program by the same author,
\texttt{cover.py}, checks the same 15578 triples with different bounds
and residue recovery. Deleting the required ray $(37,275)$ makes
both programs reject the starting triple $(104,141,70)$.
The computation by \texttt{atlas.py}, the written comparison of its loops
with \texttt{Checked} and the application of Theorem~\ref{thm:main}
to Lemma~\ref{lem:list} in the proof of the corollary lie outside Lean.

\end{document}